\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{fancyvrb}
\usepackage{fvextra}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\begin{document}
\title{A proof of Sobolewski's conjecture on monochromatic arithmetic progressions in the Thue--Morse word}
\hypersetup{pdftitle={A proof of Sobolewski's conjecture on monochromatic arithmetic progressions in the Thue-Morse word},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID \texttt{0009-0006-8032-7848}\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 22 December 2026}
\maketitle
\begin{abstract}
Let $\mathbf{t}=(t_n)_{n\ge0}$ be the binary Thue--Morse word, given by $t_n=s_2(n)\bmod 2$, where $s_2(n)$ is the sum of the binary digits of $n$. For every integer $d\ge1$, let $A_{\mathbf{t}}(d)$ denote the maximum length of a monochromatic arithmetic progression of difference $d$ in $\mathbf{t}$. We prove Conjecture~3 of Sobolewski (Theoret.\ Comput.\ Sci.\ 1018 (2024), 114815): for all $d\ge1$, $A_{\mathbf{t}}(d)\le d+5$, with equality if and only if $d=2^k-1$ for some even integer $k\ge2$. In fact, every other difference satisfies $A_{\mathbf{t}}(d)\le d+4$. Even differences reduce by halving, $d=1$ and $d=2^k-1$ are classical, and the remaining odd differences split into two regimes around powers of two. For $d=2^k+a$ with $a$ odd and $3a<2^k$, an explicit residue $r$ yields a three-term same-parity witness $(r,r+a,r+2a)$ (or a five-step carry parity contradiction when $a=1$) that violates the avoidance of three consecutive equal parities in $s_2$. For $d=2^k-q$ with $q\ge3$ odd and $3q\le 2^k$, residues $r<q$ with $s_2(r)+s_2(q-1-r)\not\equiv k\pmod 2$ are forced into the last $q-4$ steps before $2^k$ at mutual spacing at least $\lfloor 2^k/q\rfloor$, which contradicts a sharp 2-adic bound $-(m+5)\le 3D(m)\le m+3$ on the alternating convolution $D(m)=\sum_{r=0}^m(-1)^{s_2(r)+s_2(m-r)}$ for even $m\ge2$. The entire proof is formalized in Lean~4.
\end{abstract}

\section{Introduction and main result}
Let $s_2(n)$ denote the sum of the binary digits of a nonnegative integer $n$, with $s_2(0)=0$. The binary Thue--Morse word $\mathbf{t}=(t_n)_{n\ge0}$ is defined by $t_n=s_2(n)\bmod 2$. Equivalently, $\mathbf{t}$ and its bitwise complement $\overline{\mathbf{t}}=(1-t_n)_{n\ge0}$ are the two one-sided fixed points of the Thue--Morse substitution $0\mapsto 01$, $1\mapsto 10$, characterized by
\[
 w(0)=a\bmod 2,\qquad w(2i+r)=(w(i)+r)\bmod 2\quad(i\ge0,\; r\in\{0,1\}),
\]
for $a\in\mathbb{N}$ (\texttt{GTMAP.IsGTMFixedPoint 2 a w} in Lean). For $c\ge0$, $d\ge1$, and $L\ge0$, a progression $(c,c+d,\dots,c+(L-1)d)$ is \emph{monochromatic} in $w$ if $w(c+jd)=w(c)$ for all $0\le j<L$ (\texttt{GTMAP.MonoAP w c d L}). Write $A_{\mathbf{t}}(d)$ for the supremum of such lengths $L$ over all starting indices $c\ge0$; since $\overline{\mathbf{t}}$ is obtained by swapping $0$ and $1$, the value $A_{\mathbf{t}}(d)$ is the same for both fixed points.

For progressions starting at $c=0$, Morgenbesser, Shallit and Stoll~\cite{mss} proved that the maximal length $A_{\mathbf{t}}(0,d)$ satisfies $A_{\mathbf{t}}(0,d)\le d+4$ for all $d\ge1$, with equality if and only if $d=2^k-1$ for some even $k\ge2$. For arbitrary starting positions, Parshina~\cite{parshina15,parshina17} (see also Aedo et al.~\cite{aedo22,aedo24}) determined the exact value at $d=2^k-1$ and the maximum over $1\le d<2^k$:
\begin{equation}\label{eq:parshina}
 \max_{1\le d\le 2^k-2} A_{\mathbf{t}}(d)\le 2^k,\qquad
 A_{\mathbf{t}}(2^k-1)=\begin{cases}2^k+4,&\text{$k$ even,}\\ 2^k,&\text{$k$ odd,}\end{cases}
\end{equation}
for every integer $k\ge1$. Notice that \eqref{eq:parshina} bounds $A_{\mathbf{t}}(d)$ only in terms of the binary length of $d$, giving roughly $A_{\mathbf{t}}(d)<2d$ when $d$ is just above a power of two. In~\cite[Section~6, Conjecture~3]{sobolewski}, Sobolewski conjectured the sharp linear bound $A_{\mathbf{t}}(d)\le d+5$ for all $d\ge1$, together with the exact equality family. We prove this conjecture.

\begin{theorem}\label{thm:main}
Let $w$ be either fixed point of the binary Thue--Morse substitution. For every integer $d\ge1$,
\begin{enumerate}
\item every monochromatic arithmetic progression of difference $d$ in $w$ has length at most $d+5$;
\item if $d$ is not of the form $2^k-1$ with $k\ge2$ even, then every monochromatic arithmetic progression of difference $d$ in $w$ has length at most $d+4$;
\item consequently, $A_{\mathbf{t}}(d)\le d+5$ for all $d\ge1$, with equality if and only if $d=2^k-1$ for some even integer $k\ge2$.
\end{enumerate}
\end{theorem}

In Lean~4, parts~(1)--(3) are exported in namespace \texttt{SobolewskiConj3} as \texttt{thueMorse\_ap\_le\_add\_five}, \texttt{thueMorse\_ap\_le\_add\_four\_of\_not\_even\_mersenne}, and \texttt{sobolewski\_conjecture\_3}.

\section{Preliminaries and reduction to two odd regimes}
By uniqueness of fixed points (\texttt{GTMAP.isGTMFixedPoint\_eq}), any fixed point $w$ with $w(0)=a\bmod 2$ satisfies $w(i)=(a+s_2(i))\bmod 2$. Hence a progression of length $L$ starting at $c$ with difference $d$ is monochromatic in $w$ if and only if
\[
 s_2(c+jd)\equiv s_2(c)\pmod 2\qquad(0\le j<L),
\]
which we denote by $\mathrm{Flat}(c,d,L)$ (\texttt{Flat} in \path{SobolewskiConj3\_Base.lean}).

We record four basic properties of $s_2$:
\begin{itemize}
\item \emph{Bit append} (\texttt{bit}): $s_2(2x+r)=s_2(x)+r$ for all $x\ge0$ and $r\in\{0,1\}$. In particular, $s_2(2x)=s_2(x)$ and $s_2(2x+1)=s_2(x)+1$.
\item \emph{Block additivity} (\texttt{blk}): $s_2(x\cdot 2^k+y)=s_2(x)+s_2(y)$ whenever $0\le y<2^k$.
\item \emph{Bitwise complement} (\texttt{complement}): $s_2(x)+s_2(y)=k$ whenever $x+y+1=2^k$.
\item \emph{Parity of equal neighbours} (\texttt{oddPair}): if $s_2(x)\equiv s_2(x+1)\pmod 2$, then $x$ is odd. Indeed, if $x=2u$ were even then $s_2(x+1)=s_2(x)+1$. In particular, no three consecutive integers $y,y+1,y+2$ share the same parity of $s_2$, since $y$ and $y+1$ cannot both be odd.
\end{itemize}

We also use surjectivity modulo $2^k$ for odd differences and its three-term consequence.

\begin{lemma}[\texttt{hit}, \texttt{triple}]\label{lem:hit-triple}
Let $c\ge0$, $d\ge1$ be odd, and $k\ge0$.
\begin{enumerate}
\item For every $0\le r<2^k$, there exist integers $0\le j<2^k$ and $y\ge0$ such that $c+jd=y\cdot 2^k+r$.
\item Suppose $\mathrm{Flat}(c,d,L)$ holds. There do not exist $j,y,r,s,t\ge0$ with $j+2<L$, $r,s,t<2^k$, $c+jd=y\cdot 2^k+r$, $r+d=2^k+s$, $s+d=2^k+t$, and $s_2(r)\equiv s_2(s)\equiv s_2(t)\pmod 2$.
\end{enumerate}
\end{lemma}
\begin{proof}
Part~(1) follows by induction on $k$: writing $c+jd=y\cdot 2^k+(r\bmod 2^k)$ with $j<2^k$, adding $b\cdot 2^k$ to $j$ with $b\in\{0,1\}$ adds $bd\equiv b\pmod 2$ to $y$, so one of $b\in\{0,1\}$ matches the $k$-th bit $\lfloor r/2^k\rfloor$.

For part~(2), the hypotheses yield $c+(j+1)d=(y+1)2^k+s$ and $c+(j+2)d=(y+2)2^k+t$. Since $j,j+1,j+2<L$ and $r,s,t<2^k$, block additivity and $\mathrm{Flat}(c,d,L)$ give
\[
 s_2(y)+s_2(r)\equiv s_2(y+1)+s_2(s)\equiv s_2(y+2)+s_2(t)\pmod 2.
\]
Cancelling the equal parities $s_2(r)\equiv s_2(s)\equiv s_2(t)\pmod 2$ gives $s_2(y)\equiv s_2(y+1)\equiv s_2(y+2)\pmod 2$, forcing both $y$ and $y+1$ to be odd, a contradiction.
\end{proof}

We now reduce Theorem~\ref{thm:main} to two odd regimes (\texttt{core}, \texttt{oddCase} in \path{SobolewskiConj3\_Core.lean}).

\paragraph{Halving for even differences.}
Suppose $d=2d'$ is even with $d'\ge1$ and $\mathrm{Flat}(c,2d',L)$ holds. Write $c=2c'+\varepsilon$ with $\varepsilon\in\{0,1\}$. Then $c+j(2d')=2(c'+jd')+\varepsilon$, so $s_2(c+j(2d'))=s_2(c'+jd')+\varepsilon$. Cancelling $\varepsilon$ yields $\mathrm{Flat}(c',d',L)$. By strong induction on $d$, if every smaller positive difference $d'$ satisfies $L\le d'+5$, then $L\le d'+5\le 2d'+4=d+4$. Thus no even difference can exceed length $d+4$.

\paragraph{Boundary odd cases.}
Suppose $d\ge1$ is odd and $\mathrm{Flat}(c,d,L)$ holds with $L\ge d+5$.
\begin{itemize}
\item If $d=1$, then $L\ge 6>2$, so $s_2(c)\equiv s_2(c+1)\equiv s_2(c+2)\pmod 2$, forcing $c$ and $c+1$ both odd, impossible.
\item If $d=2^{k+1}-1$ ($k\ge1$), then \eqref{eq:parshina} (imported directly from \texttt{GTMAP.gtm\_ap\_exact 2 (k+1)}) gives $L\le 2^{k+1}+4=d+5$ when $k+1$ is even (and attainment of length $d+5$ by \texttt{GTMAP.gtm\_ap\_lower}), and $L\le 2^{k+1}=d+1\le d+4$ when $k+1$ is odd.
\end{itemize}

\paragraph{Partition of the remaining odd differences.}
Any remaining odd $d$ satisfies $2^k<d<2^{k+1}-1$ for a unique integer $k\ge2$ (so $2^k\ge4$). Set $q=2^{k+1}-d$ and $a=d-2^k$. Both $q$ and $a$ are odd, $q\ge3$, $a\ge1$, and $q+a=2^k$. Hence at least one of the following holds:
\begin{itemize}
\item \emph{Sub-power-of-two regime} (\texttt{minus}): $3q\le 2^{k+1}$, i.e.\ $d=2^{k+1}-q$ with $q\ge3$ odd and $3q\le 2^{k+1}$;
\item \emph{Near-power-of-two regime} (\texttt{plus}): $3a<2^k$, i.e.\ $d=2^k+a$ with $a\ge1$ odd and $3a<2^k$.
\end{itemize}
(Indeed, if $3q>2^{k+1}=2(q+a)$, then $q>2a$, so $3a<a+q=2^k$.) Sections~3 and~4 show that $\mathrm{Flat}(c,d,L)$ with $L\ge d+5$ is impossible in both regimes, completing the proof of Theorem~\ref{thm:main}.

\section{The near-power-of-two regime: \texorpdfstring{$d=2^k+a$}{d = 2\textasciicircum k + a} with \texorpdfstring{$3a<2^k$}{3a < 2\textasciicircum k}}
Suppose $d=2^k+a$ with $k\ge2$ ($2^k\ge4$), $a\ge1$ odd, $3a<2^k$, and $\mathrm{Flat}(c,d,L)$ holds with $L\ge d+5$.

\paragraph{The case $a=1$ (\texttt{plusOne}).}
Here $d=2^k+1$. By Lemma~\ref{lem:hit-triple}(1), choose $0\le j<2^k$ and $y\ge0$ with $c+jd=y\cdot 2^k+(2^k-3)$. Since $j+5<2^k+5<d+5\le L$, the terms at indices $j,j+1,j+4,j+5$ all lie in the progression and satisfy
\begin{align*}
 c+jd &= y\cdot 2^k+(2^k-3), & c+(j+1)d &= (y+1)2^k+(2^k-2),\\
 c+(j+4)d &= (y+5)2^k+1, & c+(j+5)d &= (y+6)2^k+2.
\end{align*}
By bitwise complement, $s_2(2^k-3)=k-s_2(2)=k-1$ and $s_2(2^k-2)=k-s_2(1)=k-1$, so $s_2(2^k-3)=s_2(2^k-2)$. Block additivity and $\mathrm{Flat}(c,d,L)$ at $j,j+1$ therefore give $s_2(y)\equiv s_2(y+1)\pmod 2$, whence $y$ is odd. Similarly, $s_2(1)=1=s_2(2)$ at $j+4,j+5$ gives $s_2(y+5)\equiv s_2(y+6)\pmod 2$, whence $y+5$ is odd, contradicting that $y$ and $y+5$ have opposite parities.

\paragraph{The case $a\ge3$ odd.}
It suffices to exhibit a residue $r\ge0$ with $r+2a<2^k$ and
\begin{equation}\label{eq:witness}
 s_2(r)\equiv s_2(r+a)\equiv s_2(r+2a)\pmod 2.
\end{equation}
Indeed, Lemma~\ref{lem:hit-triple}(1) yields $0\le j<2^k$ and $y\ge0$ with $c+jd=y\cdot 2^k+r$; since $j+2<2^k+2<d+5\le L$ and $r<r+a<r+2a<2^k$ with $r+d=2^k+(r+a)$ and $(r+a)+d=2^k+(r+2a)$, Lemma~\ref{lem:hit-triple}(2) immediately gives a contradiction.

For $a=11$, the inequality $33=3a<2^k$ forces $k\ge6$, so $2^k\ge64$; taking $r=12$ gives $r+2a=34<64$ and $s_2(12)=2$, $s_2(23)=4$, $s_2(34)=2$, all even. For every other odd $a\ge3$, there is in fact a witness $r<a$ (so $r+2a<3a<2^k$ automatically).

\begin{lemma}[\texttt{witness} in \path{SobolewskiConj3\_Wit.lean}]\label{lem:witness}
For every odd integer $a\ge3$ with $a\ne 11$, there exists an integer $r$ with $0\le r<a$ satisfying \eqref{eq:witness}.
\end{lemma}
\begin{proof}
If $s_2(a)$ is even, take $r=0$: then $s_2(0)=0$ and $s_2(2a)=s_2(a)$ are all even.

Assume now that $s_2(a)$ is odd. Since $a+1$ is even, write $a+1=(2n+1)2^v$ with $n\ge0$ and $v\ge1$. Then $a=2n\cdot 2^v+(2^v-1)$, so $s_2(a)=s_2(n)+v$. We check the three cases for $v$, verifying in each case that $r<a$ and that $s_2(r),s_2(r+a),s_2(r+2a)$ are all even.

\emph{Case~1: $v\ge3$ is odd.} Since $s_2(n)+v$ is odd, $s_2(n)$ is even. Also $2^v\ge8$ and $a\ge2^v-1\ge7>3$. Take $r=3$. Then $s_2(3)=2$,
\[
 r+a=(2n+1)2^v+2,\qquad r+2a=2(2n+1)2^v+1,
\]
and block additivity gives $s_2(r+a)=s_2(2n+1)+1=s_2(n)+2$ and $s_2(r+2a)=s_2(2n+1)+1=s_2(n)+2$, both even.

\emph{Case~2: $v\ge2$ is even (\texttt{evenRun}).} Since $s_2(n)+v$ is odd, $s_2(n)$ is odd, so $n\ge1$.
\begin{itemize}
\item If $n=1$ (\texttt{exceptional}), then $a=3\cdot 2^v-1$. Since $a\ne 11$ and $v\ge2$ is even, we have $v\ge4$ (in particular $2^v\ge8$). Take $r=2\cdot 2^v+4<3\cdot 2^v-1=a$. Then
\[
 r+a=5\cdot 2^v+3,\qquad r+2a=8\cdot 2^v+2,
\]
and block additivity yields $s_2(r)=2$, $s_2(r+a)=2+2=4$, $s_2(r+2a)=1+1=2$.
\item If $n\ge2$ and $s_2(n+1)$ is even, then $a=(2n+1)2^v-1\ge 5\cdot 2^v-1$. Take $r=2^v+1<a$. Then $s_2(r)=2$ (since $2^v\ge4$),
\[
 r+a=2(n+1)2^v,\qquad r+2a=2(2n+1)2^v+(2^v-1),
\]
so $s_2(r+a)=s_2(n+1)$ and $s_2(r+2a)=s_2(2n+1)+v=s_2(n)+1+v$, both even.
\item If $n\ge2$ and $s_2(n+1)$ is odd, take $r=3\cdot 2^v<5\cdot 2^v-1\le a$. Since $2^v-2$ is even and $(2^v-2)+1=2^v-1$, we have $s_2(2^v-2)=v-1$. Now $s_2(r)=2$,
\[
 r+a=(2(n+1)+1)2^v+(2^v-1),\qquad r+2a=4(n+1)2^v+(2^v-2),
\]
so $s_2(r+a)=s_2(n+1)+1+v$ and $s_2(r+2a)=s_2(n+1)+v-1$, both even.
\end{itemize}

\emph{Case~3: $v=1$ (\texttt{shortRun}).} Here $a=4n+1$ with $n\ge1$ (as $a\ge3$) and $s_2(n)=s_2(a)-1$ even. Factor $n=m\cdot 2^z$ with $m$ odd and $z\ge0$, and put $t=z+2\ge2$. Then $a=m\cdot 2^t+1$ with $s_2(m)=s_2(n)$ even, which forces $m\ge3$ (as $s_2(1)=1$ is odd). In particular $2^t\ge4$ and $a\ge3\cdot 2^t+1$.
\begin{itemize}
\item If $s_2(m+1)$ is odd, then since $m+1$ is even we have $s_2(m+2)=s_2(m+1)+1$ even. Take $r=2\cdot 2^t+2<3\cdot 2^t+1\le a$. Then $s_2(r)=2$,
\[
 r+a=(m+2)2^t+3,\qquad r+2a=(m+1)2^{t+1}+4,
\]
with $3<4\le 2^t$ and $4<8\le 2^{t+1}$, so $s_2(r+a)=s_2(m+2)+2$ and $s_2(r+2a)=s_2(m+1)+1$, both even.
\item If $s_2(m+1)$ is even and $t$ is even, take $r=2^t-1<a$. Then $s_2(r)=t$ is even,
\[
 r+a=(m+1)2^t,\qquad r+2a=(2m+1)2^t+1,
\]
so $s_2(r+a)=s_2(m+1)$ and $s_2(r+2a)=s_2(m)+2$, both even.
\item If $s_2(m+1)$ is even and $t$ is odd, then $t\ge3$ so $2^t\ge8$. Take $r=2^t+2<a$. Then $s_2(r)=2$,
\[
 r+a=(m+1)2^t+3,\qquad r+2a=(2m+1)2^t+4,
\]
with $3,4<8\le 2^t$, so $s_2(r+a)=s_2(m+1)+2$ and $s_2(r+2a)=s_2(m)+2$, both even.
\end{itemize}
This covers all cases.
\end{proof}

\section{The sub-power-of-two regime: \texorpdfstring{$d=2^k-q$}{d = 2\textasciicircum k - q} with \texorpdfstring{$3q\le 2^k$}{3q <= 2\textasciicircum k}}
In this section we shift the exponent notation by one and write $d=2^k-q$ with $q\ge3$ odd and $3q\le 2^k$ (hence $k\ge4$). Define the set of \emph{forbidden residues}
\[
 F(q,k)=\bigl\{r\in\{0,\dots,q-1\} : s_2(r)+s_2(q-1-r)\not\equiv k\pmod 2\bigr\}
\]
(\texttt{forbidden} in \path{SobolewskiConj3\_Sum.lean}).

\subsection{Tail packing of forbidden residues}
\begin{lemma}[\texttt{pack} in \path{SobolewskiConj3\_Pack.lean}]\label{lem:pack}
Suppose $d+q=2^k$ with $d$ odd, $q\ge3$ odd, $3q\le 2^k$, and $\mathrm{Flat}(c,d,L)$ holds with $L\ge d+5$. Let $t\ge1$ be an integer satisfying $tq\le 2^k$. Then
\begin{enumerate}
\item $|F(q,k)|=0$ if $q=3$, and $|F(q,k)|\le\lfloor (q-5+t)/t\rfloor$ if $q\ge5$ (uniformly $|F(q,k)|\le\lfloor ((q\dot{-}4)+t-1)/t\rfloor$ in truncated subtraction);
\item if $q=5$, then $|F(5,k)|=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
For every $r\in F(q,k)$, Lemma~\ref{lem:hit-triple}(1) gives $0\le j(r)<2^k$ and $y(r)\ge0$ with $c+j(r)d=y(r)2^k+r$. We claim $j(r)\ge d+4$. Suppose to the contrary that $j(r)<d+4$. Then $j(r)+1<d+5\le L$. Since $r<q$, we have $r+d=2^k-(q-r)<2^k$, so $c+(j(r)+1)d=y(r)2^k+(r+d)$ has the same quotient $y(r)$ modulo $2^k$. By block additivity and $\mathrm{Flat}(c,d,L)$, $s_2(r)\equiv s_2(r+d)\pmod 2$. On the other hand, $(r+d)+(q-1-r)+1=2^k$, so bitwise complement gives $s_2(r+d)+s_2(q-1-r)=k$, whence $s_2(r)+s_2(q-1-r)\equiv k\pmod 2$, contradicting $r\in F(q,k)$. Thus $d+4\le j(r)<2^k$ for every $r\in F(q,k)$.

If $q=3$, then $d+4=2^k+1>2^k$, so no such $j(r)$ exists and $|F(3,k)|=0$.

Assume $q\ge5$. We next show that for any distinct $r,s\in F(q,k)$ with $j(r)<j(s)$, we have $j(r)+t\le j(s)$ (\texttt{gap}). Write $b=j(s)-j(r)$ and suppose $1\le b<t$. Since $bd=b\cdot 2^k-bq$, we have
\[
 y(s)2^k+s = c+j(s)d = (y(r)+b)2^k+r-bq.
\]
Because $r<q\le bq$ and $(b+1)q\le tq\le 2^k$, we have $q\le 2^k+r-bq<2^k$, so the remainder of $c+j(s)d$ modulo $2^k$ is at least $q$, contradicting $s<q$. Therefore the residues $r\in F(q,k)$ map injectively under $r\mapsto \lfloor (j(r)-(d+4))/t\rfloor$ into $\{0,\dots,\lfloor (q-5+t)/t\rfloor-1\}$ (since $0\le j(r)-(d+4)<2^k-(d+4)=q-4$), giving part~(1).

For part~(2), suppose $q=5$ and pick $r\in F(5,k)$. Since $d+4=2^k-1$, we must have $j(r)=2^k-1$. Also $3q=15\le 2^k$ forces $2^k\ge16$, so $10<2^k$. By Lemma~\ref{lem:hit-triple}(1), choose $0\le i<2^k$ and $x\ge0$ with $c+id=x\cdot 2^k+10$. Notice that $c+(i+1)d=(x+1)2^k+5$ and $c+(i+2)d=(x+2)2^k+0$. Because $r<5$, the remainder $r$ differs from both $10$ and $5$ modulo $2^k$, so $j(r)\notin\{i,i+1\}$. Since $j(r)=2^k-1$, this forces $i\le 2^k-3$, hence $i+2\le 2^k-1=d+4<L$. Applying Lemma~\ref{lem:hit-triple}(2) to the triple $(10,5,0)$, whose binary digit sums $2,2,0$ are all even, yields a contradiction.
\end{proof}

\subsection{Sharp 2-adic bounds for the Thue--Morse convolution} For every $m\ge0$, define the alternating convolution
\[
 D(m)=\sum_{r=0}^m (-1)^{s_2(r)+s_2(m-r)}
\]
(\texttt{D} in \path{SobolewskiConj3\_Sum.lean}). Splitting the summation index into even $r=2u$ and odd $r=2u+1$ and using $s_2(2u)=s_2(u)$, $s_2(2u+1)=s_2(u)+1$ gives the exact recurrences (\texttt{dz}, \texttt{oddD}, \texttt{evenD})
\begin{equation}\label{eq:Drec}
 D(0)=1,\qquad D(2n+1)=-2D(n),\qquad D(2n+2)=D(n+1)+D(n)
\end{equation}
for all $n\ge0$. Indeed, for $m=2n+1$ every pair $(2u,2(n-u)+1)$ and $(2u+1,2(n-u))$ changes the parity of $s_2(u)+s_2(n-u)$ by $1$; for $m=2n+2$ the even indices $(2u,2(n+1-u))$ ($0\le u\le n+1$) sum to $D(n+1)$ and the odd indices $(2u+1,2(n-u)+1)$ ($0\le u\le n$) sum to $D(n)$. Iterating \eqref{eq:Drec} produces, for all $j\ge1$ and $i\ge1$ (and for $i\ge0$ in the fourth identity),
\begin{align}
 D(4j) &= D(2j)+D(2j-1) = D(j)-D(j-1), \label{eq:D4}\\
 D(4j+2) &= D(2j+1)+D(2j) = -D(4j), \label{eq:D42}\\
 D(8j) &= D(2j)-D(2j-1) = D(2j)+2D(j-1), \label{eq:D8}\\
 D(16i+4) &= D(4i+1)-D(4i) = -2D(2i)-D(4i), \label{eq:D164}\\
 D(16i+12) &= D(4i+3)-D(4i+2) = 4D(i)+D(4i). \label{eq:D1612}
\end{align}

\begin{lemma}[\texttt{extremes}]\label{lem:extremes}
For every integer $n\ge0$, we have $|D(n)|\le n+1$. Moreover:
\begin{enumerate}
\item if $D(n)=n+1$, then $n+1=4^r$ for some $r\ge0$;
\item if $D(n)=-(n+1)$, then $n+1=2\cdot 4^r$ for some $r\ge0$.
\end{enumerate}
\end{lemma}
\begin{proof}
We argue by strong induction on $n$. For $n=0$, $D(0)=1=4^0$. If $n=2k+1$, then $D(2k+1)=-2D(k)$, so $|D(n)|\le 2(k+1)=n+1$; equality $D(n)=n+1$ forces $D(k)=-(k+1)$, so $k+1=2\cdot 4^r$ and $n+1=4^{r+1}$, while $D(n)=-(n+1)$ forces $D(k)=k+1$, so $k+1=4^r$ and $n+1=2\cdot 4^r$. If $n=2k+2$, then $D(n)=D(k+1)+D(k)$, so $|D(n)|\le (k+2)+(k+1)=n+1$. Here equality cannot occur: $D(n)=n+1$ would force both $k+1=4^r$ and $k+2=4^s$ (impossible since $k+2\ge2$ gives $s\ge1$, hence $4\mid k+2$, whereas $4^r\not\equiv3\pmod 4$), and $D(n)=-(n+1)$ would force two consecutive integers $k+1,k+2$ to be even ($2\cdot 4^r$ and $2\cdot 4^s$).\end{proof}

\begin{lemma}[\texttt{sharp}]\label{lem:sharp}
For every integer $m\ge1$,
\begin{equation}\label{eq:sharp}
 -(2m+5)\le 3D(2m)\le 2m+3.
\end{equation}
Moreover, if $3D(2m)=-(2m+5)$, then either $2m=4^r$ or $2m=2\cdot 4^r-4$ for some integer $r\ge1$.
\end{lemma}
\begin{proof}
We argue by strong induction on $m\ge1$. First compute three base values from \eqref{eq:Drec}, \eqref{eq:D4}, \eqref{eq:D164}:
\[
 D(2)=D(1)+D(0)=-1,\qquad D(4)=-2D(0)-D(0)=-3,\qquad D(12)=D(3)-D(2)=4+1=5.
\]
These verify \eqref{eq:sharp} for $m\in\{1,2,6\}$, with lower equality only at $m=2$, where $2m=4=4^1$. Now assume $m\notin\{1,2,6\}$ and split according to $m\bmod 8$:
\begin{itemize}
\item \emph{$m$ odd ($2m=4j+2$, $j=\lfloor m/2\rfloor\ge1$).} By \eqref{eq:D42} and the induction hypothesis at $2j<m$,
\[
 -(4j+3)\le -3D(4j)=3D(4j+2)\le 4j+5=2m+3,
\]
and the lower bound is strictly greater than $-(4j+7)=-(2m+5)$.
\item \emph{$4\mid m$ ($2m=8j$, $j=m/4\ge1$).} By \eqref{eq:D8}, the induction hypothesis at $j<m$, and Lemma~\ref{lem:extremes} at $j-1$ (giving $|D(j-1)|\le j$),
\[
 -(8j+5)=-(2j+5)-6j\le 3D(2j)+6D(j-1)=3D(8j)\le (2j+3)+6j=8j+3.
\]
Equality $3D(8j)=-(8j+5)$ forces $D(j-1)=-j$, so $j=2\cdot 4^r$ ($r\ge0$) by Lemma~\ref{lem:extremes}, whence $2m=8j=4^{r+2}$.
\item \emph{$m\equiv 2\pmod 8$ ($2m=16i+4$, $i=\lfloor m/8\rfloor\ge1$).} By \eqref{eq:D164} and the induction hypothesis at $i$ and $2i$,
\[
 3D(16i+4)=-6D(2i)-3D(4i)\ge -2(2i+3)-(4i+3)=-(8i+9)>-(16i+9)=-(2m+5),
\]
and
\[
 3D(16i+4)\le 2(2i+5)+(4i+5)=8i+15\le 16i+7=2m+3.
\]
\item \emph{$m\equiv 6\pmod 8$ ($2m=16i+12$, $i=\lfloor m/8\rfloor\ge1$).} By \eqref{eq:D1612}, Lemma~\ref{lem:extremes} at $i$ (giving $|D(i)|\le i+1$), and the induction hypothesis at $2i$,
\[
 -(16i+17)=-12(i+1)-(4i+5)\le 12D(i)+3D(4i)=3D(16i+12)\le 12(i+1)+(4i+3)=16i+15.
\]
Equality $3D(16i+12)=-(16i+17)$ forces $D(i)=-(i+1)$, so $i+1=2\cdot 4^r$ ($r\ge0$) by Lemma~\ref{lem:extremes}, whence $2m=16i+12=2\cdot 4^{r+2}-4$.
\end{itemize}
This completes the induction.
\end{proof}

\begin{corollary}[\texttt{forbidden\_bound}]\label{cor:forbidden}
For every odd $q\ge3$ and every $k$ with $3q\le 2^k$, either $3|F(q,k)|\ge q-1$, or else both $4q\le 2^k$ and $3|F(q,k)|\ge q-2$.
\end{corollary}
\begin{proof}
Summing the indicator $2\cdot\mathbf{1}_{s_2(r)+s_2(q-1-r)\not\equiv k\pmod 2}=1-(-1)^k(-1)^{s_2(r)+s_2(q-1-r)}$ over $0\le r<q$ yields
\begin{equation}\label{eq:countF}
 2|F(q,k)|=q-(-1)^k D(q-1)
\end{equation}
(\texttt{countF}). Applying Lemma~\ref{lem:sharp} to the even integer $q-1\ge2$ gives $-(q+4)\le 3D(q-1)\le q+2$.

If $k$ is even, then $6|F(q,k)|=3q-3D(q-1)\ge 3q-(q+2)=2q-2$, so $3|F(q,k)|\ge q-1$.

Now assume $k$ is odd, so $6|F(q,k)|=3q+3D(q-1)$. If $3D(q-1)>-(q+4)$, then $3D(q-1)\ge -(q+3)$, hence $6|F(q,k)|\ge 2q-3$; since $6|F(q,k)|$ is even and $2q-3$ is odd, we obtain $6|F(q,k)|\ge 2q-2$, i.e.\ $3|F(q,k)|\ge q-1$.

Finally, suppose $3D(q-1)=-(q+4)$. Then $6|F(q,k)|=2q-4$, so $3|F(q,k)|=q-2$. Write $k=2s+1$, so $2^k=2\cdot 4^s$ (note $s\ge2$ because $2\cdot 4^s\ge 3q\ge9$). By Lemma~\ref{lem:sharp}, either $q-1=4^r$ or $q-1=2\cdot 4^r-4$ for some $r\ge1$. In either case $3q\le 2\cdot 4^s$ forces $4^r<4^s$ (indeed, $4^r\ge 4^s$ would give $3q\ge 3(4^s+1)>2\cdot 4^s$ in the first case, and $3q\ge 6\cdot 4^s-9>2\cdot 4^s$ in the second since $4^s\ge 16$). Because $4^r<4^s$, we have $4\cdot 4^r\le 4^s$, whence $4q=4\cdot 4^r+4\le 4^s+4\le 2\cdot 4^s=2^k$ or $4q=8\cdot 4^r-12\le 2\cdot 4^s-12<2^k$.
\end{proof}

\subsection{Closing the sub-power-of-two regime (\texttt{minus})}
Suppose $\mathrm{Flat}(c,d,L)$ holds with $d=2^k-q$, $q\ge3$ odd, $3q\le 2^k$, and $L\ge d+5$. By Corollary~\ref{cor:forbidden}:
\begin{itemize}
\item If $3|F(q,k)|\ge q-1$, apply Lemma~\ref{lem:pack}(1) with $t=3$: for $q=3$ we get $|F(3,k)|=0$, contradicting $3|F|\ge2$; for $q\ge5$ we get $|F(q,k)|\le\lfloor(q-2)/3\rfloor$, so $3|F(q,k)|\le q-2<q-1$, contradiction.
\item If $4q\le 2^k$ and $3|F(q,k)|\ge q-2$, apply Lemma~\ref{lem:pack} with $t=4$: for $q=3$ we get $|F(3,k)|=0$, contradicting $3|F|\ge1$; for $q=5$ we have $3|F(5,k)|\ge3$, contradicting Lemma~\ref{lem:pack}(2); for $q\ge7$, Lemma~\ref{lem:pack}(1) gives $|F(q,k)|\le\lfloor(q-1)/4\rfloor$, so $4|F(q,k)|\le q-1$, whence $4(q-2)\le 12|F(q,k)|\le 3(q-1)$ and $q\le 5$, contradicting $q\ge7$.
\end{itemize}
Every case yields a contradiction. Combined with Sections~2 and~3, this completes the proof of Theorem~\ref{thm:main}.

\section{Formalization and scope}
The Lean~4~\cite{lean} formalization with Mathlib~\cite{mathlib} is available at \url{https://github.com/wray-lee/oeis-conjectures-lean} (commit \nolinkurl{a468d97c3f0dd5fdf2b957be62a0f5ea679dc377}). It builds directly on \path{Proofs/GTMAP.lean} (for \texttt{GTMAP.digitSum}, \texttt{GTMAP.IsGTMFixedPoint}, \texttt{GTMAP.MonoAP}, and \texttt{GTMAP.gtm\_ap\_exact}) and adds seven files totalling 769 lines, using only three additional narrow Mathlib imports (\nolinkurl{Mathlib.Data.Finset.Card}, \nolinkurl{Mathlib.Data.Finset.Range}, and \nolinkurl{Mathlib.Algebra.BigOperators.Ring.Finset}), with zero \texttt{set\_option} overrides, \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, or custom axioms:
\begin{itemize}
\item \path{Proofs/SobolewskiConj3\_Base.lean} (94 lines): binary digit-sum identities (\texttt{bit}, \texttt{blk}, \texttt{complement}, \texttt{oddPair}), residue surjectivity (\texttt{hit}), and Lemma~\ref{lem:hit-triple}(2) (\texttt{triple}).
\item \path{Proofs/SobolewskiConj3\_Pack.lean} (91 lines): spacing (\texttt{gap}) and Lemma~\ref{lem:pack} (\texttt{pack}).
\item \path{Proofs/SobolewskiConj3\_Core.lean} (136 lines): halving reduction (\texttt{core}), boundary odd cases (\texttt{oddCase}), the case $a=1$ (\texttt{plusOne}), $a=11$, and the assembly of both regimes (\texttt{plus}, \texttt{minus}).
\item \path{Proofs/SobolewskiConj3\_Sum.lean} (212 lines): recurrences for $D(m)$, Lemma~\ref{lem:extremes} (\texttt{extremes}), Lemma~\ref{lem:sharp} (\texttt{sharp}), identity \eqref{eq:countF} (\texttt{countF}), and Corollary~\ref{cor:forbidden} (\texttt{forbidden\_bound}).
\item \path{Proofs/SobolewskiConj3\_Wit.lean} (165 lines): Lemma~\ref{lem:witness} (\texttt{witness}).
\item \path{Proofs/SobolewskiConj3.lean} (62 lines): public definition \texttt{thueMorse} and the three exported theorems \texttt{thueMorse\_ap\_le\_add\_five}, \texttt{thueMorse\_ap\_le\_add\_four\_of\_not\_even\_mersenne}, and \texttt{sobolewski\_conjecture\_3}.
\item \path{Proofs/Check/SobolewskiConj3.lean} (9 lines): \texttt{\#check} and \texttt{\#print axioms} verification.
\end{itemize}

Running \texttt{lake build Proofs.Check.SobolewskiConj3} confirms that all three exported theorems depend only on the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

This note settles Conjecture~3 of Sobolewski~\cite{sobolewski} for the binary Thue--Morse word and its complement. It does not determine individual exact values of $A_{\mathbf{t}}(d)$ for differences $d\ne 2^k-1$, nor does it address the Rudin--Shapiro word or general pattern sequences (Conjectures~1, 2, 4, and~5 of~\cite{sobolewski}).

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily
AI-generated (produced with Claude, Anthropic) under the direction of
the responsible person, Yufeng Liu (Hokkaido University, ORCID
\texttt{0009-0006-8032-7848}); no human author is claimed.
Version~2 corrects the reference for mathlib.

\end{document}